\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.01in,vmargin=0.91in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}

\pdftrailerid{}
\hypersetup{pdftitle={Optimal Degree Dependence in Product-State Approximations to Quantum States},pdfauthor={Daniel Berlin}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\id}{\mathbf 1}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\KL}{\mathsf D}
\newcommand{\TC}{\operatorname{TC}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\LO}{\mathrm{LO}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Optimal Degree Dependence in Product-State\\Approximations to Quantum States}
\author{Daniel Berlin}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We prove a sharp bound on how well the two-site marginals of a many-body quantum state can be
approximated by those of a fully separable state. For every state of $n$ quantum systems of local
dimension $d$, there exists a single fully separable state with identical one-site marginals and
mean two-site trace-norm error $O(\sqrt{d/D})$ over the edges of every simple $D$-regular graph
simultaneously. This improves the $D^{-1/3}$ dependence of Brand\~ao and Harrow. Examples on
qubits show that the exponent $1/2$ is optimal at fixed local dimension. For weighted graphs,
we obtain the same bound with $1/D$ replaced by the probability that two independent random-walk
steps from a common stationary starting vertex have the same endpoint, resolving Conjecture~9
of Brand\~ao and Harrow. As a consequence, every Hamiltonian obtained by averaging two-site terms
of norm at most one over the edges admits a pure product state whose energy is within the same
error of the ground energy. The approximation theorem, energy bound and qubit sharpness examples
have been formalized in Lean.\footnote{Lean source:
\href{https://github.com/dberlin/random-agent-research/tree/main/quantum-product-states}{\nolinkurl{github.com/dberlin/random-agent-research/tree/main/quantum-product-states}}.}
\end{abstract}

\section{One state for every graph}\label{sec:one}

A two-site interaction tests only a marginal of a many-body state. To approximate many such tests, it is
important to allow classical correlations between the sites. For example, a fair mixture of the two constant
bit strings already has a separable description, but the product of its marginals gets the probability of
agreement wrong by $1/2$ on \emph{every} pair. Our approximation uses one common string of measurement
outcomes. The factor assigned to site $i$ uses some of those outcomes, always omitting the outcome at $i$
itself. Two factors can thus use different parts of the same string. In particular no site need be discarded
because its outcome is useful elsewhere.

Write $\rho$ for an arbitrary state on $(\C^d)^{\otimes n}$, $d\ge2$, and $\rho_T$ for its marginal on $T$.
Fully separable means a convex combination of products over individual sites. We use trace norm $\|\cdot\|_1$
without a factor of $1/2$, operator norm $\|\cdot\|$, and natural logarithms. Constants $C$ may change from
line to line and are absolute unless subscripted. Empty sums and maxima are zero.

\begin{theorem}[Simultaneous rounding]\label{th:main}
There is a fully separable $\sigma$ with $\sigma_i=\rho_i$ for every $i$ such that, writing
$e_{ij}=\|\rho_{ij}-\sigma_{ij}\|_1$ for $i\ne j$ and $e_{ii}=0$, we have
\begin{align}
 \sum_{j\ne i}e_{ij}^2&\le 81d\ln d &&\text{for every }i,\label{eq:star}\\
 \sum_{i<j}v_{ij}e_{ij}^2&\le C d\sum_i\max_{j\ne i}v_{ij}
 &&\text{for every symmetric }v\ge0\text{ entrywise}.\label{eq:allocation}
\end{align}
In fact $e_{ij}^2\le r_{ij}+r_{ji}$ with nonnegative directed charges satisfying
$\sum_{j\ne i}r_{ij}\le Cd$ for every $i$.
\end{theorem}

A star can receive charges from all its leaves. Thus the directed statement does not remove $\ln d$ from
\eqref{eq:star}. It does remove it from the following graph bound.

\begin{corollary}[Weighted graphs and energy]\label{cor:graph}
Let $G$ be a symmetric array of nonnegative weights of sum one on ordered pairs. Set
\[
 \pi_i=\sum_j G_{ij},\qquad A_{ji}=G_{ij}/\pi_i,\qquad
 \kappa=\sum_{i,j}\pi_i A_{ji}^2,
\]
omitting zero-mass sites. The same $\sigma$ satisfies, for all $G$,
\begin{equation}\label{eq:graph}
 \sum_{i,j}G_{ij}e_{ij}\le \min\{2,\ 9\sqrt{d\ln d\,\kappa},\ C\sqrt{d\kappa}\}.
\end{equation}
For $H=\sum_{i,j}G_{ij}H_{ij}$ with Hermitian terms of norm at most one on the indicated sites
(diagonal terms are one-site), there exists a pure product state of energy at most $\lambda_{\min}(H)$
plus the right side of \eqref{eq:graph}. On the uniform simple loopless $D$-regular graph, $D\ge1$,
$\kappa=1/D$ and the normalization for symmetric terms is $H=\frac{2}{nD}\sum_{\{i,j\}\in E}H_{ij}$.
\end{corollary}
\begin{proof}
Two independent steps from the same $i\sim\pi$ coincide with probability $\kappa$. Rowwise
Cauchy--Schwarz in \eqref{eq:star}, followed by Jensen with weights $\pi_i$, gives the middle bound.
For the last one take $v_{ij}=\pi_i\pi_j/(\pi_i+\pi_j)$ on distinct active sites. Then
\[
 \sum_i\max_{j\ne i} v_{ij}\le1,\qquad
 \sum_{i<j}G_{ij}^2/v_{ij}=\sum_{i\ne j}G_{ij}^2/\pi_i\le\kappa.
\]
Apply Cauchy--Schwarz to $2\sum_{i<j}G_{ij}e_{ij}$ using \eqref{eq:allocation}. The trivial bound is two.
For energy take $\rho$ to be a ground state. Trace duality bounds the change in energy, and decomposing
$\sigma$ into pure products gives a component of no higher energy. This last choice depends on $H$; it
need not approximate all the marginals.
\end{proof}

\paragraph{The weighted conjecture.}
We use the numbering of Brand\~ao and Harrow \cite{BH}, arXiv:1310.0017v2. Their Theorems 3, 6, 8 and 17
and Conjecture 9 correspond respectively to Theorems 4, 7, 9 and 15 and Conjecture 10 in the author's
final manuscript \cite{BHjournal}. Theorem 3 of \cite{BH} gives $12(d^2\ln d/D)^{1/3}$.
Theorem 8 gives $14(d^4\ln d\,\tr(A^2)\|\pi\|_2^2)^{1/8}+\|\pi\|_2^2$. Conjecture 9 asks to replace
$\tr(A^2)\|\pi\|_2^2$ by a power of $q=\sum_{i,j}\pi_i A_{ij}^2$. With their column-stochastic
convention this printed sum differs from $\kappa$: each unordered off-diagonal pair contributes
\[
 G_{ij}^2\frac{(\pi_i+\pi_j)(\pi_i-\pi_j)^2}{\pi_i^2\pi_j^2}
\]
to $q-\kappa$. Thus \eqref{eq:graph} works for either reading. Even keeping their numerical constant,
\[
 \min\{2,9\sqrt{d\ln d\,\kappa}\}\le\sqrt{18}(d\ln d\,\kappa)^{1/4}
 \le14(d^4\ln d\,q^2)^{1/8},
\]
by the geometric mean and $\ln d\le d^2$. This proves the conjecture with power two, without the additive
term.

\paragraph{Comparisons and further results.}
Bergamaschi \cite[Theorems 2.1 and 2.2]{Berg} gives ground- and free-energy bounds of order
$n^{(k-1)/3}m^{2/3}$ for a sum of $m$ bounded interactions at fixed locality $k$ and dimension $d$.
For $m$ distinct pairs with uniform weights, $\kappa$ is the number of active vertices divided by $2m$,
so our unnormalized energy error is $O(\sqrt{dnm})$. Negari et al.\ \cite{Neg} obtain a $D^{-1/2}$ rate
for quadratic fermionic Hamiltonians, using their fermionic structure. Here the local terms are arbitrary
qudit operators. Matching-based monogamy estimates for rank-one projector Hamiltonians \cite{JK} and
bounds for permutation-invariant states \cite{JWX,Ye} concern different restrictions. No symmetry of
$\rho$, or efficient method of optimizing product energies, is assumed here.

Sections~\ref{sec:posterior} and \ref{sec:smooth} prove Theorem~\ref{th:main}. The first uses entropy and
a variance bound for reconstructing an observable; the second splits the cost of reconstruction between
the endpoints. Section~\ref{sec:sharp} gives the matching degree example. Sections~\ref{sec:finite}
and \ref{sec:cluster} treat positive temperature and clusters. Sections~\ref{sec:higher}
and \ref{sec:core} use pair incidences for general locality and for a necessary condition on low-energy
circuit depth. Section~\ref{sec:conditional} treats the distinct problem of approximating a conditional
state by the product of its own marginals.

\section{Leaving out one measurement}\label{sec:posterior}

\subsection{The common experiment}

Fix a probability law $\nu$ on finitely many complex unit vectors $y$, with $P_y=\ket y\bra y$, such that
\begin{equation}\label{eq:design}
 \E_\nu P_y^{\otimes r}=\frac{\sum_{\tau\in S_r}U_\tau}{d(d+1)\cdots(d+r-1)}\qquad(1\le r\le4),
\end{equation}
where $U_\tau$ permutes factors. Indeed a standard complex Gaussian vector is its independent length times
a Haar unit vector. In the Gaussian moment, matching the conjugated with the unconjugated coordinates
gives the sum over permutations (a coordinate used $s$ times contributes $s!$); the squared length has
gamma law of shape $d$ and scale one, giving the denominator. The joint Haar moment vector lies in the
convex hull of the compact image of the sphere in a finite-dimensional real space. Carath\'eodory's
theorem gives the finite law, a weighted projective $4$-design. Use the same measurement
$\Lambda$ with effects $d\nu(y)P_y$ at every site. In particular the outcome density relative to $\nu$
on state $b$ is $t_y=d\bra y b\ket y$. The second moment gives the inversion formula
\begin{equation}\label{eq:inverse}
 Z=\sum_y\tr(d\nu(y)P_y Z)\big((d+1)P_y-\id\big).
\end{equation}
The matrix in parentheses has trace norm $2d-1$.

Let $X$ be the common outcome string with law $\Lambda^{\otimes n}(\rho)$. Given outcomes on $T$, the
conditional state on its complement is the partial trace against their product effect, divided by the
outcome probability. It has the prescribed conditional measurement law, and averaging over the outcomes
recovers the original marginal. Null histories may be ignored; for an impossible next outcome take the
posterior equal to its prior.

For a fixed $p\in[0,1]$ draw $S$ by including sites independently with probability $p$, independently of $X$.
Set
\begin{equation}\label{eq:sigma}
 R_i=\rho_{i\mid X_{S\setminus\{i\}}},\qquad
 \sigma(p)=\E_{S,X}\bigotimes_i R_i,\qquad \sigma=\int_0^1\sigma(p)\,dp.
\end{equation}
Equivalently, for the final mixture choose $|S|$ uniformly from $0,\ldots,n$, then a uniform set of that
size: $\int_0^1p^r(1-p)^{n-r}\,dp=1/((n+1)\binom nr)$. The rule for $R_i$ applies even when $i\in S$.
We compute a product from overlapping conditional states, not by retaining systems after measuring them.
Each one-site mean is $\rho_i$ at every $p$.

For $i\ne j$ first reveal $S$ outside this pair and the outcomes there. Call this the outside history,
with expectation $\E_{\rm out}$ at fixed $p$. Write $A=i$, $B=j$, let $\omega$ be the resulting two-site
state, and put
\[
 a=\omega_A,\qquad b=\omega_B,\qquad \Delta=\omega-a\otimes b.
\]
Write $X_i=X'$, $X_j=Y$ for the two outcomes. If neither or just one site belongs to $S$, the conditional
mean product is $a\otimes b$, by averaging the possibly updated factor. If both belong, it is
$\E[a_{\mid Y}\otimes b_{\mid X'}]$. Replacing the first factor by $a$ and averaging the second shows
that its distance from $a\otimes b$ is at most
\begin{equation}\label{eq:extra}
 \E_Y\|a_{\mid Y}-a\|_1\le\min\{\|\Delta\|_1,\sqrt{2I(A:Y)}\}.
\end{equation}
Indeed the left side is the trace norm after measuring $B$ in $\Delta$; apply contractivity and Pinsker's
inequality. We use $S(a)=-\tr a\ln a$ for entropy when the argument is a state,
$\KL(a\|b)=\tr a(\ln a-\ln b)$ for relative entropy on nested supports, and mutual information
$I(A:B)=\KL(\omega\|a\otimes b)$. In particular
$I(A:Y)=S(a)-\E_Y S(a_{\mid Y})=\E_Y\KL(a_{\mid Y}\|a)$. We use the standard data-processing inequality
for relative entropy. Pinsker in this normalization follows by measuring the positive part test of the
difference and applying binary Pinsker (the binary relative entropy has second derivative at least four
in its first parameter).

\begin{lemma}[Information integral]\label{lem:budget}
For any concave one-site functional $L$, let $U_i(p)=L(\rho_i)-\E L(R_i)$. Then
\begin{equation}\label{eq:derivative}
 U_i'(p)=\sum_{j\ne i}\E_{\rm out}\big[L(a)-\E_Y L(a_{\mid Y})\big].
\end{equation}
All summands are nonnegative and their sum integrates to at most the range of $L$.
\end{lemma}
\begin{proof}
First give every site other than $i$ a separate inclusion probability. The expectation is affine in each.
Differentiating in the probability for $j$ subtracts the value when $j$ is excluded from that when it is
included, leaving the outside history unchanged. Restricting to the diagonal sums these derivatives, with
the sign in \eqref{eq:derivative}. The posterior averages to $a$, so concavity gives the sign, and
$U_i(0)=0$ gives the integral bound.
\end{proof}

\subsection{Only the measured dimension enters}

\begin{lemma}[One-sided reconstruction]\label{lem:oneside}
For a bipartite state $\omega$ with $B$ of dimension $d$ and $A$ of arbitrary finite dimension,
\begin{equation}\label{eq:oneside}
 \|\omega-\omega_A\otimes\omega_B\|_1\le 7\sqrt{d I(A:Y)},\qquad Y=\Lambda(B).
\end{equation}
\end{lemma}
\begin{proof}
Take a Hermitian contraction $H$ and set
\[
 K=H-(\tr_B H)\otimes\id_B/d,\qquad G_y=(d+1)\bra y K\ket y,
\]
where the matrix element is on $B$. Then $\tr_B K=0$, $\|K\|\le2$, and $\|G_y\|\le4d$.
Compare the joint classical-quantum state of $Y,A$ to the product of its marginals. Under either law,
read $y$ and measure $G_y$ spectrally, keeping its eigenvalue $V$. By \eqref{eq:inverse} the difference
of means is $\tr K\Delta=\tr H\Delta$. Write $\E_0$ for expectation under the product law.

We claim $\E_0 V^2\le12d$. It suffices to bound $\E_\nu t_yG_y^2$ as an operator. By linearity take
$b=\ket0\bra0$ in a suitable basis and write $K_{uv}=\bra u K\ket v$. In the expansion of
$|y_0|^2\sum_{u,v,r,s}\bar y_u y_v\bar y_r y_s K_{uv}K_{rs}$, pair the indices $(0,u,r)$ with
$(0,v,s)$. A pairing fixing $u$ to $v$ or $r$ to $s$ vanishes on summation by $\tr_B K=0$.
The other three pairings in \eqref{eq:design} give
\[
 \E_\nu t_y G_y^2=\frac{d+1}{d+2}\left(\tr_B K^2+
 \sum_u K_{u0}K_{0u}+\sum_u K_{0u}K_{u0}\right).
\]
Each positive sum is bounded by $\sum_{u,v}K_{uv}K_{vu}=\tr_B K^2\le4d\id_A$, proving the claim.

For $0<s\le1/(4d)$ use $e^x\le1+x+x^2$ on $[-1,1]$ to get
$\ln\E_0 e^{sV}\le s\E_0V+12ds^2$. The relative entropy of the two output laws is at most $I=I(A:Y)$
by data processing and at least $s\E V-\ln\E_0e^{sV}$ by nonnegativity relative to the exponentially
tilted reference. Applying this also to $-V$ gives
$|\tr H\Delta|\le I/s+12ds$. Take $s=\sqrt{I/(16d)}$ for $0<I\le1/d$, let $s\downarrow0$ for $I=0$,
and use the trivial trace bound two for $I>1/d$. Supremizing proves \eqref{eq:oneside}.
\end{proof}

Write $e_{ij}(p)=\|\rho_{ij}-\sigma(p)_{ij}\|_1$ and
$J_{ij}(p)=\E_{\rm out}I(A:Y)$. Combining \eqref{eq:extra} with Lemma~\ref{lem:oneside} and averaging
back to $\rho_{ij}$ gives, by Jensen,
\begin{equation}\label{eq:entropyrow}
 e_{ij}(p)^2\le81d J_{ij}(p),\qquad \sum_{j\ne i}\int_0^1 J_{ij}(p)\,dp\le\ln d.
\end{equation}
The integral is Lemma~\ref{lem:budget} with $L=S$. Another application of Jensen proves \eqref{eq:star}.

\section{Splitting the cost between the endpoints}\label{sec:smooth}

We replace entropy by the concave functional
\[
 L(a)=\tr\sqrt{R},\qquad R=(a+\id/d)/2.
\]
Concavity follows, for example, by writing $\tr\sqrt R$ as the infimum of
$\tfrac12\tr(RT^{-1}+T)$ over $T>0$: expand the Hilbert--Schmidt square of
$T^{-1/2}\sqrt R-T^{1/2}$, with equality at $T=\sqrt R$. The range is at most $\sqrt d$ by
Cauchy--Schwarz. Smoothing the functional keeps its eigenvalue weights finite. We do not smooth the
measurement or change the output state.

For the pair history of Section~\ref{sec:posterior} set
\[
 S_y=(a_{\mid y}+\id/d)/2,\qquad D_y=\sqrt{S_y}-\sqrt R,\qquad
 \delta_y=\tr R^{-1/2}D_y^2.
\]
Since $\E_\nu t_y S_y=R$, expanding the square and cycling inside the trace gives
\begin{equation}\label{eq:eta}
 \eta_A:=\E_\nu t_y\delta_y=2\big(L(a)-\E_Y L(a_{\mid Y})\big).
\end{equation}
Define $\eta_B$ with the roles exchanged. We first record the moment estimate used below and again in
Section~\ref{sec:cluster}.

\begin{lemma}[Fourth moment]\label{lem:fourth}
If $F(y)=\bra y M\ket y$ for traceless Hermitian $M$, then
$\E_\nu F^4\le9(\E_\nu F^2)^2$. For a nonnegative weighted sum $Z$ of squared moduli of traceless
matrix forms, not necessarily Hermitian, $\E_\nu Z^2\le9(\E_\nu Z)^2$.
\end{lemma}
\begin{proof}
For a standard complex Gaussian vector in an eigenbasis, the form is $\sum_i m_i(E_i-1)$, with eigenvalues
$m_i$ and independent unit-mean exponentials $E_i$. Its variance is $\sum m_i^2$ and its fourth moment is
$9\sum_i m_i^4+6\sum_{i<j}m_i^2m_j^2\le9(\sum_i m_i^2)^2$. Dividing out the independent squared radius
to pass to the sphere only reduces the fourth-to-squared-second ratio by Cauchy--Schwarz.
The second and fourth moments agree with the design by \eqref{eq:design}. Split each complex form into
real and imaginary Hermitian forms and apply the $L^2(\nu)$ triangle inequality to the sum of squares.
\end{proof}

\begin{lemma}[Two-sided reconstruction]\label{lem:twoside}
For two $d$-dimensional systems,
\begin{equation}\label{eq:twoside}
 \|\Delta\|_1^2\le C\sqrt d\,(\eta_A+\eta_B).
\end{equation}
\end{lemma}
\begin{proof}
If either gap exceeds $1/(144\sqrt d)$, use $\|\Delta\|_1\le2$. Otherwise choose eigenbases of $R$
and $(b+\id/d)/2$ with eigenvalues $\lambda_a$ and $\mu_b$ respectively, using $a,b$ as indices below.
All eigenvalues are at least $1/(2d)$. Define
\[
 g_{ac}=\frac{1}{\max(\lambda_a,\lambda_c)\sqrt{\min(\lambda_a,\lambda_c)}},\qquad
 \|Z\|_g^2=\sum_{a,c}g_{ac}|Z_{ac}|^2,
\]
and define $h_{be}$ from $\mu$ in the same way. We will estimate the entries of $\Delta$ first with
$g$, then with $h$, and use the sum of the weights in trace duality.

\paragraph{The square-root increment.}
Expanding $S_y-R=\sqrt R D_y+D_y\sqrt R+D_y^2$ gives
\begin{equation}\label{eq:increment}
 \|S_y-R\|_g^2\le C_0(\delta_y+\sqrt d\,\delta_y^2).
\end{equation}
Indeed $(\sqrt{\lambda_a}+\sqrt{\lambda_c})^2g_{ac}\le4(\lambda_a^{-1/2}+\lambda_c^{-1/2})$,
so the squared norm of the linear part is at most $8\delta_y$. For the quadratic part use positivity of
$D_y^2$ to get $|(D_y^2)_{ac}|^2\le(D_y^2)_{aa}(D_y^2)_{cc}$ and use
$g_{ac}\le\sqrt{2d}/\sqrt{\lambda_a\lambda_c}$. Its squared norm is at most $\sqrt{2d}\,\delta_y^2$.
The squared triangle inequality proves \eqref{eq:increment}.

\paragraph{Keeping the typical outcomes.}
Let $T_y=t_y(S_y-R)=(d/2)\bra y\Delta\ket y$ and $Z=\|T_y\|_g^2$. The identity holds also at null
outcomes, as the unnormalized conditional state then vanishes. Each entry of $T_y$ is a traceless form
in $y$ since $\tr_B\Delta=0$. By Lemma~\ref{lem:fourth}, $\|Z\|_{L^2(\nu)}\le3\E_\nu Z$.
The event $t_y>144$ or $t_y\delta_y>1/\sqrt d$ has $\nu$-probability at most $2/144$ by Markov and
\eqref{eq:eta}. Its contribution to $\E_\nu Z$ is at most half by Cauchy--Schwarz. Off this event,
\eqref{eq:increment} gives $Z\le145C_0t_y\delta_y$. Consequently
\begin{equation}\label{eq:entries}
 \frac{d}{4(d+1)}\sum_{a,b,c,e}g_{ac}|\Delta_{ab,ce}|^2=\E_\nu Z\le C_1\eta_A.
\end{equation}
Here the second moment of each matrix form is its Hilbert--Schmidt square divided by $d(d+1)$, the
trace term being zero. The same estimate holds with $h_{be}$ and $\eta_B$.

\paragraph{Trace duality.}
For any contraction $H$ we claim
\begin{equation}\label{eq:dual}
 \sum_{a,b,c,e}\frac{|H_{ab,ce}|^2}{g_{ac}+h_{be}}\le4\sqrt d.
\end{equation}
Split the sum according to the ordering of the two $\lambda$'s and the two $\mu$'s, assigning ties once.
When $\lambda_a\ge\lambda_c$ and $\mu_b\ge\mu_e$, the reciprocal weight is at most
$(g_{ac}h_{be})^{-1/2}\le(\lambda_a\mu_b)^{3/4}$. Each row has squared norm at most one, and
$\sum_a\lambda_a^{3/4},\sum_b\mu_b^{3/4}\le d^{1/4}$. This part costs at most $\sqrt d$, as does
the reverse ordering by columns. When $\lambda_a\ge\lambda_c$ and $\mu_e\ge\mu_b$, the bound is
\[
 \sqrt{\lambda_a\mu_e}(\lambda_c\mu_b)^{1/4}
 \le\tfrac12(\lambda_a\sqrt{\mu_b}+\mu_e\sqrt{\lambda_c}).
\]
Sum the first term by rows and the second by columns, using $\sum_b\sqrt{\mu_b},\sum_c\sqrt{\lambda_c}
\le\sqrt d$. Reversing both inequalities exchanges rows and columns. This proves \eqref{eq:dual}.
Weighted Cauchy--Schwarz for $\tr H^*\Delta$ using \eqref{eq:entries} in both orientations and
\eqref{eq:dual} proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
By \eqref{eq:extra} the conditional error is at most $2\|\Delta\|_1$ irrespective of the two inclusion
bits. Put $a_{ij}(p)=\E_{\rm out}\eta_A$ for $A=i,B=j$. Jensen and Lemmas~\ref{lem:twoside}
and \ref{lem:budget} give
\begin{equation}\label{eq:directed}
 e_{ij}(p)^2\le C\sqrt d\,(a_{ij}(p)+a_{ji}(p)),\qquad
 \sum_{j\ne i}\int_0^1a_{ij}(p)\,dp\le2\sqrt d.
\end{equation}
Thus $r_{ij}=C\sqrt d\int_0^1 a_{ij}(p)\,dp$ works by Jensen. Multiplying by $v_{ij}$ and charging
each directed term to its own row maximum proves \eqref{eq:allocation}.
\end{proof}

\section{Sharpness of the degree exponent}\label{sec:sharp}

\begin{theorem}\label{th:lower}
For arbitrarily large $D$ there are field-free two-qubit interactions of norm at most one on $K_{D,D}$
whose average has minimum product energy at least $\lambda_{\min}+c/\sqrt D$ for an absolute $c>0$.
There is also a state with mean edge trace error at least $c/\sqrt D$ against every fully separable state.
\end{theorem}
\begin{proof}
Take $D=2^r$ and the sign matrix $M_{ij}=(-1)^{i\cdot j}$ indexed by binary $r$-tuples. Orthogonality of
characters gives $MM^{\mathsf T}=D\id$. For the moment maximize the sum of
\[
 h_{ij}=M_{ij}X_iY_j+D^{-1/2}Z_i Z_j,
\]
where $X,Y,Z$ are the Pauli matrices and $i,j$ are on opposite sides. Each norm is at most two. For a
product write $x,y,z_L,z_R$ for the corresponding vectors of means. Its score is at most
\[
 \sqrt D\big(\|x\|_2\|y\|_2+\|z_L\|_2\|z_R\|_2\big)\le D^{3/2},
\]
by the matrix norm bound, Cauchy--Schwarz and $x_i^2+z_i^2\le1$ on the left, $y_j^2+z_j^2\le1$ on the
right. The all-zero computational state attains equality.

Instead prepare $\exp(i\theta\sum M_{ij}X_iX_j)\ket0^{\otimes2D}$ and put $u=2\theta$. We obtain
\begin{equation}\label{eq:pauli}
 M_{ij}\langle X_iY_j\rangle=\sin u\cos^{D-1}u,\qquad
 \langle Z_iZ_j\rangle=\cos^{2D-2}u.
\end{equation}
Indeed the gates commute. A Pauli generator $P$ anticommuting with $Q$ gives
$e^{-i\theta P}Qe^{i\theta P}=Q\cos u-iPQ\sin u$; commuting generators do nothing.
For $X_iY_j$ only gates at $j$ matter. Any sine from another left site leaves an unmatched $X$ there,
with zero expectation. The $ij$ sine produces $M_{ij}Z_j$, and the all-cosine term has zero expectation.
For $Z_i Z_j$ the common edge commutes, and the other incident edges have distinct outer endpoints,
so only cosines survive.

At $u=c_0/\sqrt D$, $c_0=1/4$, the score divided by $D^{3/2}$ tends to
$c_0e^{-c_0^2/2}+e^{-c_0^2}>1$ (use $e^{-x}\ge1-x$). Negate each term, divide by two and average over
$D^2$ edges. The trial energy beats every product, hence every separable state, by $\Omega(D^{-1/2})$.
Trace duality on the terms gives the asserted marginal error for the trial state.
\end{proof}

The same lower bound holds at any fixed $d\ge2$: compress the Pauli matrices to a two-dimensional
summand, extending by zero. The projected local states have trace at most one, so the same Bloch bounds
hold. For the separate question of the dimension factor, recall the example of \cite[p.~12]{BH}. On the
complete graph on $d$ sites of dimension $d$ use the swap on each edge. The alternating unit vector
$(d!)^{-1/2}\sum_{\pi\in S_d}\operatorname{sgn}(\pi)\ket{\pi(1)\cdots\pi(d)}$ has every swap expectation
$-1$; products give $\tr(\rho_i\rho_j)\ge0$. Thus a uniform bound $f(d)/\sqrt D$ requires
$f(d)=\Omega(\sqrt d)$. These two examples do not give joint sharpness for every $d,D$.

\section{The product variational principle at positive temperature}\label{sec:finite}

Absorb the inverse temperature and sign into a Hermitian operator $H$ and use maximization. Allow
arbitrary one-site terms and a positive definite product reference $U=\bigotimes_i U_i$ of trace one,
with each $U_i$ a state. Write
\[
 H=\sum_i H_i+\sum_{i<j}H_{ij},\qquad w_{ij}=\|H_{ij}\|,\qquad
 s=\sum_{i<j}w_{ij}^2,\qquad R=ds.
\]
Add all interactions on the same pair \emph{before} taking the norm and squaring; splitting a term into
copies cannot reduce this budget. Define
\[
 F=\ln\tr\exp(\ln U+H),\qquad
 P=\max_{\tau=\bigotimes_i\tau_i}\{\tr H\tau-\KL(\tau\|U)\}.
\]
The trials here are products of possibly mixed states. With $\rho=\exp(\ln U+H-F\id)$ the objective at
any state $\tau$ equals $F-\KL(\tau\|\rho)$, so $F$ is the unrestricted maximum.

\begin{theorem}\label{th:thermal}
The variational deficit satisfies
\begin{equation}\label{eq:thermal}
 0\le F-P\le C\min\{\sqrt{Rn},\ R[1+\ln(1+n/R)]\}.
\end{equation}
With $K=81R/2$ and $L=n\ln d$, one also has the explicit bounds
\begin{equation}\label{eq:thermalexplicit}
 F-P\le\min\{\sqrt{KL},\ K\ln(1+(L+\sqrt{KL})/K)\}.
\end{equation}
The bounds are zero at $R=0$ by continuity.
\end{theorem}
\begin{proof}
For $R=0$ the optimizer is a product. Otherwise use \eqref{eq:sigma} for $\rho$ and let
\[
 A(p)=\sum_i\E\KL(R_i\|U_i),\qquad B=\tr H\rho-P,\qquad u(p)=B-A(p).
\]
Because $\E R_i=\rho_i$, the reference terms in $A$ are constant, and \eqref{eq:derivative} gives
$A'=\sum_{i\ne j}J_{ij}\ge0$, with $A(1)-A(0)\le L$. Moreover
\begin{equation}\label{eq:chain}
 \int_0^1 A(p)\,dp\le\KL(\rho\|U),\qquad F-P\le\int_0^1 u(p)\,dp.
\end{equation}
To see the first inequality assign independent uniform priorities to all sites. Given priority $p$ at $i$,
its predecessors have exactly the mask law on the other sites. Conditional entropy of $i$ given measured
predecessors is at least that given the quantum predecessors by data processing. For each order the latter
entropies sum to $S(\rho)$ by the chain rule. The linear reference terms sum to $-\tr\rho\ln U$, proving
\eqref{eq:chain} without equating quantum and measured information.

The mean objective of the individual product trials at $p$ is $\tr H\sigma(p)-A(p)\le P$. One-site terms
cancel. By Cauchy--Schwarz and the average of both orientations in \eqref{eq:entropyrow},
\begin{equation}\label{eq:ode}
 u(p)\le\sum_{i<j}w_{ij}e_{ij}(p)\le\sqrt{K A'(p)}.
\end{equation}
Integrating gives $\int_0^1u\le\sqrt{KL}$ and hence $u(0)\le L+\sqrt{KL}$. While $u>0$, we have
$-u'\ge u^2/K$. Since $u$ is nonincreasing, writing $u_+=\max(u,0)$ and integrating the reciprocal
from any $a$ with $0\le a\le p$ gives
\[
 u_+(p)\le\frac{u_+(a)}{1+(p-a)u_+(a)/K}.
\]
Integration from zero proves \eqref{eq:thermalexplicit}.

To avoid a dimension logarithm, use \eqref{eq:directed} \emph{before} averaging the output over $p$.
For every $a\in[0,1]$, the nonnegative gap integrals extend to the full interval, so
$\int_0^a\sum_{i<j}e_{ij}(p)^2\,dp\le Cdn$. Cauchy--Schwarz in both the edges and $p$ gives
\[
 \int_0^a u(p)\,dp\le C\sqrt{Rna}.
\]
At $a=1$ this yields the square-root bound, which also suffices for the other bound when $R\ge n$.
If $0<R<n$, take $a=R/n$. The initial integral costs $O(R)$ and monotonicity gives $u_+(a)\le Cn$.
The remaining integral is at most $K\ln(1+Cn/K)$ by the reciprocal estimate. This proves
\eqref{eq:thermal}.
\end{proof}

\paragraph{Why a logarithm of the system size remains.}
Even diagonal qubit interactions require it. Take $U=\id/2^N$ on $N$ sites and
$H=N^{-1}\sum_{i<j}Z_i Z_j$, so $s=(N-1)/(2N)$. Dephasing preserves the energy and cannot increase the
relative entropy cost. A product of means $m_i$ has energy at most $\tfrac12\sum_i m_i^2$ by
Cauchy--Schwarz, and its binary relative entropy cost is at least this by Pinsker. Thus $P=0$, attained
by $U$. For independent fair signs $x_i$ write $M=\sum_i x_i$. Using the moment generating function of
a standard Gaussian and rescaling gives
\[
 e^F=e^{-1/2}\E e^{M^2/(2N)}=
 e^{-1/2}\sqrt{\frac{N}{2\pi}}\int_{\mathbb R}\exp\{N(\ln\cosh y-y^2/2)\}\,dy.
\]
On $|y|\le N^{-1/4}$ Taylor's theorem gives $\ln\cosh y-y^2/2\ge-Cy^4$, hence $F-P\ge\tfrac14\ln N-O(1)$.
For a budget $1/2\le s_0=o(n)$ take $\lfloor2s_0\rfloor$ independent blocks of sizes differing by at most
one. Their squared costs sum to at most $s_0$ and their gaps add, giving $\Omega(s_0\ln(n/s_0))$.
This lower bound concerns the size dependence, not a missing $\ln d$ factor.

\section{Products across unequal clusters}\label{sec:cluster}

Fix any partition $\mathcal B$ into blocks, with no restriction on block dimension. Give unordered pairs
weights $w_{ij}\ge0$ of sum one, combining weights on the same pair before squaring, and write
\[
 s_{\rm cross}=\sum_{\substack{i<j\\\text{different blocks}}}w_{ij}^2,
 \qquad I_B=I(B:B^c)_\rho.
\]
\begin{theorem}\label{th:cluster}
For each $0<h\le1/2$ there is a mixture $\tau$ of products across $\mathcal B$ with
\begin{equation}\label{eq:cluster}
 \sum_{i<j}w_{ij}\|\rho_{ij}-\tau_{ij}\|_1
 \le 8h+\frac{Cd}{h}\sqrt{s_{\rm cross}\sum_{B\in\mathcal B}I_B}.
\end{equation}
In particular the error can be made $O((d^2s_{\rm cross}\sum_B I_B)^{1/4})$.
\end{theorem}

For uniform edges on a simple $D$-regular graph and blocks of common size $m$, let $\bar\Phi$ be the mean
of $|\partial B|/(mD)$ and $\bar I$ the mean of $I_B$. Then $s_{\rm cross}=2\bar\Phi/(nD)$ and
$\sum_B I_B=n\bar I/m$. Thus we get $O((d^2\bar\Phi\bar I/(mD))^{1/4})$ in place of
$9(d^2\bar\Phi\bar I/(mD))^{1/6}+1/m+m/n$ in \cite[Theorem 6]{BH}; the general form addresses the
nonregular extension asked for there on p.~39.

\begin{lemma}[Two local measurements]\label{lem:twoPOVM}
For Hermitian $Z$ on two sites,
$\|Z\|_1\le Cd\|\Lambda^{\otimes2}(Z)\|_1$.
\end{lemma}
\begin{proof}
We give the moment argument for the design used here; compare \cite[Theorem 15]{MWW} and
\cite[Lemma 16]{BH}. Put $W=d^2\bra{x\otimes y}Z\ket{x\otimes y}$ for independent $x,y\sim\nu$.
Writing $\|\cdot\|_2$ for Hilbert--Schmidt norm, the identity and swap terms on each site give
\[
 \E W^2=\left(\frac{d}{d+1}\right)^2
 \left((\tr Z)^2+\|\tr_1Z\|_2^2+\|\tr_2Z\|_2^2+\|Z\|_2^2\right).
\]
Every real Hermitian form $f$ in one variable satisfies $\|f\|_{L^4}\le C\|f\|_{L^2}$: split off its
mean, use Lemma~\ref{lem:fourth} on the traceless part and add by the triangle inequality. Expand
$W=\sum_r f_r(x)g_r(y)$ in a real $L^2(\nu)$-orthonormal basis of the space of such forms in $x$.
Each coefficient $g_r$ is a Hermitian form in $y$. The one-variable bound and Minkowski give
\[
 (\E W^4)^{1/2}\le C\left\|\E_x W^2\right\|_{L^2(y)}
 =C\left\|\sum_r g_r^2\right\|_{L^2(y)}\le C'\sum_r\E_y g_r^2=C'\E W^2.
\]
Interpolate under the design law itself: H\"older gives
$\E |W|\ge(\E W^2)^{3/2}/(\E W^4)^{1/2}$ unless $W=0$ almost surely, in which case $Z=0$.
Now $\E|W|=\|\Lambda^{\otimes2}(Z)\|_1$ and $\|Z\|_1\le d\|Z\|_2$. Only polynomial moments through
order four in the projectors were transferred from Haar measure, not the absolute first moment.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cluster}]
Draw $p$ and all $u_B$ independently uniformly on $[0,h]$. Given the rates $z_B=p+u_B$, reveal each
site in $B$ independently at rate $z_B$. Let $S$ denote the revealed sites. Conditional on $X_S$, take
the product of the block marginals of the state on $S^c$, filling sites of $S$ with fixed one-site states.
Average to obtain $\tau$. A pair meets $S$ with probability at most $4h$, contributing at most $8h$ in
total. For any fixed mask, an untouched internal pair is exact after averaging outcomes. For an untouched
crossing pair the conditional error is between its conditional state and the product of its marginals.
By Lemma~\ref{lem:twoPOVM} and Pinsker, its mean square over the outside outcomes is at most
$Cd^2 I(X_i:X_j\mid X_{S\setminus\{i,j\}})$. At fixed rates we can drop the probability that both
endpoints were untouched in this nonnegative upper bound.

For a fixed block $B$ and fixed rates set
$F_B(z)=\E_S I(X_{S\cap B}:X_{S\setminus B})$. Differentiation in the rates gives
\begin{equation}\label{eq:mixed}
 \partial_{z_B}\sum_{C\ne B}\partial_{z_C}F_B
 =\sum_{i\in B,\ j\notin B}\E_S I(X_i:X_j\mid X_{S\setminus\{i,j\}}).
\end{equation}
Indeed as in Lemma~\ref{lem:budget}, each mixed discrete difference adds one letter on each side. With
old strings $U,V$ the difference is $I(UX_i:VX_j)-I(UX_i:V)-I(U:VX_j)+I(U:V)
=I(X_i:X_j\mid U,V)$. In particular the mixed derivative is nonnegative.

Fix the offsets outside $B$ and change variables $(p,u_B)\mapsto(p,z_B)$ with unit Jacobian. At fixed
$z_B$ the sum of outside derivatives is the derivative in $p$. Enlarge $0\le p\le h$, $p\le z_B\le p+h$
to $[0,h]\times[0,2h]$ by nonnegativity. Integrating the mixed derivative over this rectangle gives
the difference of the values at $p=h$ and $p=0$ with $z_B=2h$, since both corners with $z_B=0$ vanish.
This is at most $I_B$ by data processing. Dividing by $h^2$ and averaging the offsets bounds the expected
sum on the right of \eqref{eq:mixed} by $I_B/h^2$. Sum over blocks, use Jensen over histories and
Cauchy--Schwarz with the crossing weights to obtain \eqref{eq:cluster}. Balance the two terms when the
resulting $h$ is at most $1/2$, using the trivial error two otherwise. If the product under the radical
vanishes, let $h\downarrow0$ and use compactness of the convex hull of block products.
\end{proof}

\section{Higher locality and small-set expansion}\label{sec:higher}

We now use a different distribution of the mask rate in \eqref{eq:sigma}, but still one state for all
supports. The following quantities will also control block rounding. For a fixed pair use a mask $T$
on the other sites at rate $p$ and set
\begin{equation}\label{eq:b}
 b_{ij}(p)=\E_T I(X_i:X_j\mid X_T),\qquad b_{ij}=\int_0^1 b_{ij}(p)\,dp,
 \qquad \sum_{j\ne i} b_{ij}\le\ln d.
\end{equation}
Indeed $b_{ij}(p)\le J_{ij}(p)$ by data processing on site $i$ and \eqref{eq:entropyrow} applies.
Although $b_{ij}$ is symmetric, its row bound uses the entropy of a quantum site, not the logarithm of the
number of measurement outcomes.

\begin{theorem}[Codegrees]\label{th:k}
Fix $k\ge2$. The separable state $\sigma_*=3\int_{1/3}^{2/3}\sigma(p)\,dp$ preserves one-site marginals
and for every set $e$ of at most $k$ sites satisfies
\begin{equation}\label{eq:local}
 \|\rho_e-(\sigma_*)_e\|_1\le M_{d,k}\left(\sum_{\{i,j\}\subseteq e} b_{ij}\right)^{1/2},
 \qquad M_{d,k}=(2d-1)^k\sqrt2(1+\sqrt k)3^{(k-1)/2}.
\end{equation}
For any list of such supports of nonnegative weights $w_e$, let $c_{ij}=\sum_{e\supseteq\{i,j\}}w_e$.
Then
\begin{equation}\label{eq:codegree}
 \sum_e w_e\|\rho_e-(\sigma_*)_e\|_1
 \le M_{d,k}\sum_{i<j} c_{ij}\sqrt{b_{ij}}
 \le M_{d,k}\sqrt{\tfrac12 n\ln d\sum_{i<j}c_{ij}^2}.
\end{equation}
\end{theorem}
\begin{proof}
Take $2\le |e|\le k$. Given the mask and outcomes outside $e$, write $Q$ for the conditional law of
$X_e$. For $J=S\cap e$ the measured product trial averaged over the inner outcomes has law
\[
 Q'=\E_{X_e\sim Q}\bigotimes_{i\in e} Q(X_i\in\cdot\mid X_{J\setminus\{i\}}).
\]
Put $Q^0=\bigotimes_{i\in e} Q_i$ and $\TC(Q)=\KL(Q\|Q^0)$. Convexity in the first argument and
additivity on products give
\[
 \KL(Q'\|Q^0)\le\sum_{i\in e} I_Q(X_i:X_{J\setminus\{i\}})\le k\TC(Q).
\]
For the last step the divergence to $Q^0$ includes the information of each single variable with all
the others, plus the total correlation of the others. Thus Pinsker through $Q^0$ bounds
$\|Q-Q'\|_1$ by $\sqrt2(1+\sqrt k)\sqrt{\TC(Q)}$. Tensoring \eqref{eq:inverse} converts the error
back to trace norm at cost at most $(2d-1)^k$.

Order the sites of $e$. Total correlation is the sum over new sites of their information with the
preceding string. Expanding each string by the chain rule makes one term per unordered pair, conditioned
on a prescribed subset of the other sites of $e$. On averaging the outside outcomes we condition also
on the outside string. For each pair, the ordinary mask on its complement realizes the prescribed
inside pattern with probability at least $3^{-(k-2)}$ on the middle interval. Keeping just that pattern
in the nonnegative mask sum bounds this term in expectation by $3^{k-2}b_{ij}(p)$. Averaging $p$ costs
at most another factor three relative to the full integral. Jensen proves \eqref{eq:local}.
Bound the square root of a sum by the sum of square roots, collect the weights, then use
Cauchy--Schwarz and \eqref{eq:b} to obtain \eqref{eq:codegree}.
\end{proof}

For a $D$-regular $k$-uniform hypergraph with $m=nD/k$ edges, uniform probability and maximum pair
codegree $\Delta_2$, we have $\sum c_{ij}=\binom{k}{2}$ and $\max c_{ij}=\Delta_2/m$.
Thus the error is $O_{d,k}(\sqrt{\Delta_2/D})$. In particular this applies on linear hypergraphs
(no pair repeated), without requiring density on the scale of all $k$-sets.

\begin{theorem}[Small-set expansion]\label{th:expand}
Let $H=m^{-1}\sum_{r=1}^m H_r$, $m\ge1$, with indexed Hermitian terms of norm at most one on at most
$k$ sites each. Write $D_i$ for the number incident to $i$, and $c_{ij}$ here for the number incident to
both. If $c_{ij}\le\varepsilon(D_i+D_j)$ for all distinct $i,j$, then the mean term-marginal error of
$\sigma_*$ is at most
\begin{equation}\label{eq:epsilon}
 \delta=M_{d,k}\sqrt{\binom{k}{2}k\ln d}\,\sqrt\varepsilon.
\end{equation}
No commutativity or regularity is required. A pure product reaches energy at most
$\lambda_{\min}(H)+\delta$, and for every eigenvalue there is a pure product expectation within $\delta$.
\end{theorem}
\begin{proof}
Use unit weights in the first inequality of \eqref{eq:codegree}. By Cauchy--Schwarz,
\[
 \Big(\sum_{i<j}c_{ij}\sqrt{b_{ij}}\Big)^2\le
 \Big(\sum_{i<j}c_{ij}\Big)\Big(\sum_{i<j}c_{ij}b_{ij}\Big)
 \le \binom{k}{2}m\,\varepsilon\sum_i D_i\sum_{j\ne i}b_{ij}.
\]
Now $\sum_iD_i\le km$ and \eqref{eq:b} gives the result after division by $m$. Apply the energy
selection of Corollary~\ref{cor:graph} to both signs of $H$. Pure product expectations form a compact
interval by continuity and connectedness of the product of unit spheres. Its endpoints approximate the
extreme eigenvalues, proving the last assertion, which does not claim approximate eigenvectors.
\end{proof}

Aharonov and Eldar \cite[Definitions 2 and 3]{AE} put particles on the left of a bipartite graph and
indexed terms on the right, joining a particle to terms acting nontrivially on it. They require
$|\Gamma(S)|\ge(1-\varepsilon)\sum_{i\in S}D_i$ for every set of at most $k$ particles, where $\Gamma(S)$
counts distinct neighboring terms. The hypothesis of Theorem~\ref{th:expand} is exactly the restriction
to pairs, by inclusion--exclusion. In this incidence calculation identical interactions with different
indices are distinct neighbors; this is not the squared interaction budget of Section~\ref{sec:finite}.
Their Theorem 1 gives linear error $2kd\varepsilon$ for commuting Hamiltonians in its range. The next
consequence answers the noncommuting approximation question in \cite[p.~40]{BH} for this expansion
notion, with square-root rather than linear error.

\begin{corollary}[Classical certificates]\label{cor:np}
For fixed $d,k$, take an explicit indexed list as in Theorem~\ref{th:expand}, with binary site indices,
rational real and imaginary matrix entries and rational thresholds $a<b$. Promise that the expansion
hypothesis holds and that $b-a\ge\delta+\gamma$ for inverse-polynomial slack $\gamma>0$ in the input
length. Distinguishing $\lambda_{\min}(H)\le a$ from $\lambda_{\min}(H)\ge b$ is in NP.
\end{corollary}
\begin{proof}
List one nonzero vector $v_i$ of complex rationals per active site, at most $km$ sites, regardless of the
largest label. Evaluate the energy of the product of $v_iv_i^*/(v_i^*v_i)$ by exact rational arithmetic,
accepting precisely when it is strictly below $b$. Each contraction has bounded dimension and the bit
lengths in adding the $m$ fractions are polynomial (even multiplying all denominators adds their bit
lengths). No evaluation of $\delta$ is needed.

In the YES case round the unit vectors from Theorem~\ref{th:expand} to Euclidean error at most
$\min\{1/4,\gamma/(16k)\}$, using $O(1+\log^+(k\sqrt d/\gamma))$ bits per coordinate, where
$\log^+ x=\max(0,\log_2 x)$. Normalizing costs at most twice the original distance by the reverse
triangle inequality, and projector trace distance is at most twice the unit-vector distance by expanding
the difference of outer products. Tensor telescoping therefore costs at most $\gamma/4$ per term, giving
energy strictly below $b$. In the NO case every state has energy at least $b$.
\end{proof}

\paragraph{Linear hypergraphs attain the exponent.}
For $k\ge3$ take $D=2^r\ge k$ and label each side of Theorem~\ref{th:lower} by the field of order $D$.
Make $k-2$ new parts, each with $D$ sites, indexed by distinct nonzero slopes $\alpha$. Append the site
$i+\alpha j$ of each part to the edge $(i,j)$. Any two labels in distinct parts determine $i,j$ uniquely
by solving the two linear equations, and every one label has $D$ preimages. Thus the hypergraph is linear
and $D$-regular. Use the maximizing interactions
\[
 (2\id+h_{ij})\otimes\bigotimes_{\alpha}\ket0\bra0_{\,i+\alpha j},
\]
where the projectors belong to their respective new parts. The shift makes the old factor positive, so
multiplying its product expectation by numbers in $[0,1]$ cannot increase it. With all new sites zero
we attain the shifted old product optimum and retain the full trial advantage. Without positivity one
could suppress negative scores. The terms act on all $k$ sites, though their Pauli expansions need not
be homogeneous. Negation and division by four give norm-at-most-one minimization with the same order of
gap. For $k=2$ use Theorem~\ref{th:lower} directly.

A set of $\ell\le k$ sites loses at most $\binom{\ell}{2}$ neighbors from its degree sum: a term meeting
$r\ge1$ of them loses $r-1\le\binom r2$, and no pair is repeated. Hence $\varepsilon=(k-1)/(2D)$ suffices.
This proves sharpness of the square-root exponent for \emph{product} witnesses, not a computational
lower bound. High degree alone need not suffice; compare the four-local obstruction of \cite{AN} and the
three-site example in Section~\ref{sec:core}.

\section{Repeated pairs and low-depth states}\label{sec:core}

Return to weights: $H=\sum_e w_e H_e$ with $\sum w_e=1$, $w_e\ge0$, $|e|\le k$, $\|H_e\|\le1$.
Discard inactive sites, and set
\[
 D_i=\sum_{e\ni i}w_e,\qquad c_{ij}=\sum_{e\supseteq\{i,j\}}w_e.
\]
For $\alpha>0$ call a pair heavy if $c_{ij}>\alpha(D_i+D_j)$. Give each heavy edge weight $c_{ij}$.
Since $\sum_{j\ne i}c_{ij}\le(k-1)D_i$, this graph has maximum degree at most $(k-1)/\alpha$.
The next result allows arbitrary repetitions \emph{within} blocks, even when all terms cross blocks.

\begin{theorem}[Rounding by crossing pairs]\label{th:blocks}
Fix a partition and mark an exceptional sublist of total weight $\delta$. Let $c'_{ij}$ count the common
weight of the remaining terms. Suppose for all pairs in different blocks that
$c'_{ij}\le\alpha(D_i+D_j)$, using the \emph{original} degrees. For every $\rho$ there is a mixture $\tau$
of products over blocks with
\begin{equation}\label{eq:blocks}
 \sum_e w_e\|\rho_e-\tau_e\|_1\le 2\delta+C_{d,k}\alpha^{1/(k+1)}.
\end{equation}
In particular we may mark exactly the terms containing a crossing heavy pair. If every block has size
at most $b$, one can instead preserve every whole-block marginal exactly at cost
$2\delta+C_{d,k}(b^{k-1}\alpha)^{1/(k+1)}$.
\end{theorem}
\begin{proof}
Choose $0<h\le1/4$, take $p$ uniform on $[h,2h]$ and reveal sites independently at rate $p$. As in
Theorem~\ref{th:cluster}, on each block use its unrevealed marginal conditional on $X_S$, tensored with
fixed one-site fillers on its revealed sites. These choices give one compatible global block product for
each history; use the same fillers for every term. Average over histories. Exceptional terms cost at most
$2\delta$. The remaining terms meeting $S$ cost at most $4kh$ on average by a union bound. For fixed masks,
untouched internal terms are exact on averaging outcomes.

Consider an untouched nonexceptional term $e$. Conditional on the outside history, let $Q$ be its outcome
law. The measured trial law is the product of its marginals on the nonempty block intersections. If these
substrings in some order are $Y_1,\ldots,Y_r$, the divergence from $Q$ to that product is
\[
 \sum_{\ell=2}^r I_Q(Y_\ell:Y_1\cdots Y_{\ell-1}).
\]
Expanding the first argument by the chain rule and then the second gives one conditional information per
crossing pair, with a prescribed subset of the other members of $e$ in the conditioning. For example
$I(ij:l)=I(i:l)+I(j:l\mid i)$, with no charge for the pair $i,j$. Outside outcomes remain in the
conditioning after averaging.

As in Theorem~\ref{th:k}, keep the corresponding inside pattern in the ordinary mask sum outside that
pair. Since both $p$ and $1-p$ are at least $h$, the cost is at most $h^{-(k-2)}$. Dropping the probability
that the term itself was untouched only increases the nonnegative bound. Integrating with density $1/h$
on $[h,2h]$ now costs at most $h^{1-k}b_{ij}$ per pair in total. Pinsker, \eqref{eq:inverse} on the
physical sites of $e$ and Cauchy--Schwarz in the unmarked weights (of sum at most one) bound the
untouched contribution by
\begin{align*}
 &(2d-1)^k\sqrt{2h^{1-k}\sum_{\{i,j\}\ \mathrm{crossing}}c'_{ij} b_{ij}}\\
 &\hspace{12mm}\le (2d-1)^k\sqrt{2h^{1-k}\alpha\sum_i D_i\sum_{j\ne i} b_{ij}}
 \le (2d-1)^k\sqrt{2k\ln d\,\alpha h^{1-k}}.
\end{align*}
Here \eqref{eq:b} and $\sum_iD_i\le k$ use no block dimension. Adding the other costs and taking
$h=\alpha^{1/(k+1)}$ proves \eqref{eq:blocks} when this is at most $1/4$; otherwise use error two.

For exact internal marginals take instead, from the same mask and string, the product of
$\rho_{B\mid X_{S\setminus B}}$ over blocks $B$. Each whole block averages to its original state.
For a term $e$ let $U_e$ be the union of the incident blocks. If $S\cap U_e=\varnothing$, all factors
on the term use precisely $X_S$ and the preceding conditional estimate applies. At fixed $p$ the sum
over outside masks $T\subseteq e^c$ now carries the additional factor
$\mathbf 1_{T\cap(U_e\setminus e)=\varnothing}$. This is an \emph{unnormalized} restriction of a
nonnegative sum, bounded by the unrestricted sum; conditioning and dividing by the probability of this
event would lose the estimate. The contamination cost becomes $4kbh$. Balance with the preceding radical
using $h=(\alpha/b^2)^{1/(k+1)}$ and the trivial cutoff (the product of the original block marginals
suffices there). In either version $\alpha=0$ follows by compactness as $h\downarrow0$. The size-free
version need not preserve internal marginals exactly.
\end{proof}

\subsection{A necessary core for persistent circuit depth}

We specify the quantifiers. Consider a family with fixed $d,k$ and sizes tending to infinity. Assume some
$\eta>0$ has the following property: for every fixed depth $t$ and fixed gate arity bound $q\ge2$,
for all sufficiently large members, every state prepared from product inputs by a depth-at-most-$t$
circuit of arity at most $q$ has energy at least $\lambda_{\min}(H)+\eta$. Gates may have arbitrary
connectivity and circuits may be chosen nonuniformly. The proof needs only unitary preparations without
ancillas. We call this the strong eventual no-low-energy-trivial-states (NLTS) condition. For context
see Freedman and Hastings \cite[Definition 1.3]{FH} and Anshu, Breuckmann and Nirkhe \cite[Theorem 1]{ABN}.
In particular we require eventual exclusion at each fixed depth, not just the absence of one fixed bound
working for every size as in the quantifier order of \cite{FH}.

\begin{theorem}\label{th:core}
Under this condition there are fixed $\alpha,\delta_0>0$ such that for every fixed integer $b\ge1$,
eventually every partition into blocks of size at most $b$ has weight at least $\delta_0$ in terms containing
a crossing heavy pair. Moreover, for each such $b$ and all sufficiently large members there is a nonempty
induced subgraph on $V'$ of the heavy graph with
\begin{equation}\label{eq:mass}
 \sum_{i\in V'}D_i\ge\frac{\delta_0}{k-1},\qquad
 \sum_{\substack{i\in A,\ j\in V'\setminus A\\ \{i,j\}\ \mathrm{heavy}}} c_{ij}
 \ge\frac{\delta_0}{2k}\sum_{i\in A}D_i\quad (A\subseteq V',\ |A|\le b).
\end{equation}
\end{theorem}
\begin{proof}
Choose $2\delta_0+C_{d,k}\alpha^{1/(k+1)}<\eta/2$. If the first assertion fails for a fixed $b$ along a
subsequence, apply Theorem~\ref{th:blocks} to a ground state there. A pure block product component has
energy below $\lambda_{\min}+\eta/2$. Each pure block can be prepared by a unitary on at most $b$ sites,
in parallel on disjoint blocks. This already contradicts the stated quantifiers. Equivalently, with a
fixed universal one- and two-site gate set one may approximate the blocks to trace error less than
$\eta/(2k)$: density and compactness give a finite collection of approximating circuits for each size at
most $b$, hence bounded depth. Partial trace is contractive and telescoping the at most $k$ incident
blocks costs less than $\eta/2$ per term.

The sum of crossing heavy weights counts each exceptional term at least once, so every such partition
has crossing weight at least $\delta_0$. Repeatedly peel off as a block any nonempty set of at most $b$
remaining vertices violating the boundary inequality within the remaining graph. The total paid boundary
is at most $\delta_0/2$ since $\sum_i D_i\le k$, with degrees kept at their original values. Put the
remainder into singleton blocks. Its internal heavy weight must be at least $\delta_0/2$, so it is
nonempty. Twice that weight is at most $(k-1)\sum_{i\in V'}D_i$ by the row bound. At termination no
violating set remains, giving \eqref{eq:mass}.
\end{proof}

The subgraph and the starting size can depend on $b$; this is fixed-scale weighted expansion, not spectral
expansion or hardness of a restricted Hamiltonian. Conversely, if for every target accuracy one can
choose $b,\alpha$ and such partitions uniformly so that the right side of \eqref{eq:blocks} is below that
accuracy, the same selection and preparation give bounded-depth witnesses. Slowly growing blocks do not
imply constant depth. For blocks of size $O(\log n)$ on $n$ active sites, a rational block-product witness
still has polynomial length for explicit rational input and inverse-polynomial spare precision: specify the
partition and $d^{|B|}$ amplitudes per block, using the rounding proof of Corollary~\ref{cor:np} with
$d^{|B|}$ in place of $d$. Each term meets at most $k$ blocks, so contracting and adding the rational
expectations takes polynomial time. The verifier need only check the partition, vector sizes and energy.

\subsection{Two tests of the incidence criterion}

Take disjoint pairs $\{a_i,b_i\}$ and singletons $z_j$, $1\le i,j\le N$, and all triples
$\{a_i,b_i,z_j\}$ with uniform weights. Every term crosses the displayed blocks. Maximize the mean of
$\ket{\Phi}\bra{\Phi}_{a_i b_i}\otimes\ket0\bra0_{z_j}$ for
$\ket\Phi=(\ket{00}+\ket{11})/\sqrt2$. By Cauchy--Schwarz the squared overlap with a product on the pair
is at most $1/2$, attained at $\ket{00}$. Bell pairs and zero singletons attain one. Yet each crossing
ratio $c_{a_i z_j}/(D_{a_i}+D_{z_j})$ (likewise for $b_i$) is $1/(2N)$, so block rounding works with
vanishing error for \emph{arbitrary} interactions on this pattern.

More generally use the edges of a simple $b_N$-regular bipartite expander between pair labels and
singleton labels with $b_N\to\infty$. The ratios become $1/(2b_N)$. For example, if every set of at most
$N$ labels has at least $c b_N$ boundary edges per label, splitting into bounded components requires
removing at least a $c$ fraction by summing boundaries and counting deletions twice. Indeed surviving
incidences connect the same labels in the physical system, with the two members of every surviving pair
connected. Thus the approximation does not rely on deleting a small fraction to make components small.

In the other direction, start with two-site terms on a bounded-degree expander with uniform or uniformly
comparable positive edge weights. Split each edge into many terms with private spectator sites, retaining
both original endpoints in each support and preserving that edge's total weight. The original common and
incident masses are unchanged, so each old edge has ratio bounded below by a positive constant. For small
fixed $\alpha$ these edges remain heavy; expansion forces constant crossing mass for bounded blocks.
Adding these spectators does not by itself yield a vanishing-error bound from this criterion.

\section{Conditioning and the norm of the remaining test}\label{sec:conditional}

The previous sections compare unconditional marginals with a mixture. A different question asks whether,
after seeing a short measurement transcript, the remaining systems look like the product of their
\emph{conditional} marginals. The distinction matters even on separable inputs.

\begin{theorem}[Conditional trace test]\label{th:prefix}
For integers $k\ge2$ and $1\le t\le n-k$ there is $0\le m<t$ with the following property. Draw a uniform
ordered sample of $k+m$ distinct sites, retaining the first $k$ and measuring the other $m$ by $\Lambda$.
Write $Z$ for the conditioning outcomes, numbering the retained sites by position. Then
\begin{equation}\label{eq:prefix}
 \E\left\|\rho_{1\cdots k\mid Z}-\bigotimes_{j=1}^k\rho_{j\mid Z}\right\|_1^2
 \le \frac{49d\ln d\,k(k-1)^2}{2t}.
\end{equation}
The expectation includes the indices and outcomes.
\end{theorem}
\begin{proof}
For fixed indices and outcomes split off the last site of each successive prefix of length $j=2,\ldots,k$.
The triangle inequality bounds the norm by the sum of these $k-1$ split errors, since tensoring with the
remaining single-site states preserves trace norm. Its square is bounded by $k-1$ times the sum of their
squares. By Lemma~\ref{lem:oneside} the $j$th squared error is at most $49d$ times the information of
the previous quantum prefix with a measurement of site $j$ in the conditional state. Only site $j$'s
dimension enters this factor.

For fixed $j$, draw a uniform ordered prefix of $j-1$ sites followed by $t$ more distinct sites. Let
$S_m$ denote the mean entropy of this quantum prefix after measuring the first $m$ additional sites.
The above information averaged over indices and outcomes equals $S_m-S_{m+1}$: the additional site
measured last can play the role of position $j$, since dropping unused positions of a uniform permutation
leaves a uniform sample. Thus summing over $0\le m<t$ costs at most $(j-1)\ln d$. Average the bound for
the full square over $m$, using $\sum_{j=2}^k(j-1)=k(k-1)/2$, and select one $m$.
\end{proof}

Brand\~ao and Harrow \cite[Theorem 17, Eq.~(20)]{BH} give $4\ln(d)(18d)^k k^2/t$ for the squared test.
Berta, Borderi, Fawzi and Scholz \cite[Theorem 2.5]{BBFS} already obtain polynomial dependence without
symmetry. Their displayed first-moment bound uses a one-sided measurement distortion $f(B\mid\cdot)$,
with e.g.\ $f(B\mid\cdot)\le\sqrt{18d^3}$ discussed on p.~7. Their prefix argument itself permits
truncating the conditioning budget and retaining squares before averaging: a distortion factor followed
by Pinsker would cost $2f(B\mid\cdot)^2$ per information increment. Our improvement here is the direct
$49d$ information-to-squared-error factor, not polynomiality, truncation or the prefix argument.

\subsection{A bounded number of measurement batches does not suffice for the local test}

For a traceless Hermitian difference $Z$ on two sites write
$\|Z\|_{\LO}=\sup_{M,N}\|(M\otimes N)(Z)\|_1$ over separate local measurements. Half this norm is the
largest difference in acceptance probabilities when a referee processes both outcomes. Classical total
variation $\TV$ is half the $\ell^1$ distance. The question after \cite[Eq.~(20)]{BH} asks about removing
the dimension power for this local norm. We put the norm \emph{inside} the expectation, so the test may
know the transcript and the target indices.

\begin{theorem}[Bounded-batch obstruction]\label{th:LO}
Fix $R\ge1$. For all sufficiently large integers $L$ there is a fully separable state on $n=(R+1)L$
sites of dimension $d=L^2$ with the following property. Condition on at most $t=\lfloor L^{1/4}\rfloor$
fresh sites in at most $R$ batches. Each batch may choose its indices and single-site measurements using
earlier transcripts and shared randomness, with no within-batch feedback. After conditioning, draw a
uniform distinct pair $i,j$ among the unmeasured sites. For the complete transcript $T$,
\[
 \E\|\rho_{ij\mid T}-\rho_{i\mid T}\otimes\rho_{j\mid T}\|_{\LO}^2
 \ge \frac{c}{(R+1)^2}
\]
with an absolute $c>0$. In particular a bound $O(\ln d/t)$ fails in this model.
\end{theorem}

\begin{lemma}[Projective decompositions]\label{lem:hide}
In dimension $L^2$ there are $L$ decompositions of the identity, indexed by $a\in[L]$, into orthogonal
rank-$L$ projections $P_{ab}$, $b\in[L]$, such that
\begin{align}
 \tr(P_{ab}P_{ce})/L&\le 1/100\quad(a\ne c),\label{eq:cross}\\
 \E_{a,b}\TV\big(M(P_{ab}/L),M(\id/d)\big)&\le C/\sqrt L\quad\text{for every one-site measurement }M,
 \label{eq:hide}
\end{align}
where $a,b$ are independent uniform labels.
\end{lemma}
\begin{proof}
Take independent Haar bases, each divided into $L$ blocks. We use the standard concentration inequality
on products of spheres (see \cite[Theorem 2.7]{Adam} and the random-unitary uncertainty relations there):
for a $K$-Lipschitz real function of independent uniform complex unit vectors in dimension $d$, in product
Euclidean distance, deviations of size $u$ from its mean have probability at most
$2\exp(-cdu^2/K^2)$. For a fixed projection of rank $L$, squared projection length has mean $1/L$ and
Lipschitz constant at most two. Condition on one basis and apply this to each vector of another; a
polynomial union bound gives \eqref{eq:cross} with probability tending to one.

For every array of signs $s_{ab}$ define
\[
 T_s=\frac1L\sum_a\left(\sum_b s_{ab}P_{ab}-\frac{\sum_b s_{ab}}{L}\id\right).
\]
For a fixed unit vector $x$, its coordinates in the independent bases are independent uniform sphere
vectors. The quadratic form $\bra x T_s\ket x$ is a centered average of $L$ functions each of Lipschitz
constant at most two, since the signed sum in one basis has norm one. Its product Lipschitz constant is
at most $2/\sqrt L$. Thus at threshold $M_0/\sqrt L$ the failure probability is at most
$2\exp(-cM_0^2 d)$. Take a $1/4$-net of the unit sphere of size at most $9^{2d}$ (pack disjoint balls of
radius $1/8$ at a maximal separated set). A union bound over the net and $2^{L^2}$ sign arrays succeeds
for large absolute $M_0$. Approximating a maximizing vector by a net point costs at most $\|T_s\|/2$,
so simultaneously $\|T_s\|\le2M_0/\sqrt L$. Fix bases satisfying both conclusions.

Choosing signs separately for each $x$ shows
$L^{-1}\sum_{a,b}|\bra xP_{ab}\ket x-1/L|\le2M_0/\sqrt L$.
For an effect $w\ket x\bra x$ the average absolute probability difference is therefore at most
$2M_0 w/(d\sqrt L)$. Refine positive effects spectrally and sum the weights, whose total is $d$.
For general outcome spaces the same calculation integrates against the trace measure of the POVM,
whose positive matrix density has trace one almost everywhere. Coarsening cannot increase variation.
This proves \eqref{eq:hide}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:LO}]
Choose independent uniform labels $B_0,\ldots,B_R$ in $[L]$. Conditional on these, use a product of
$R+1$ cohorts of $L$ sites each: cohort zero consists of copies of the basis state $\ket{B_0}$, and
cohort $j\ge1$ of copies of $P_{B_{j-1},B_j}/L$. Mix over the labels. The conditional state on untouched
sites is the same mixture with posterior label weights.

Compare the experiment to one with the same adaptation rule but with tracial inputs in batch
$a=1,\ldots,R$ at all levels $j\ge a$. Pad with empty batches if necessary. In this ideal experiment,
before batch $a$ all past nontracial inputs have used levels at most $a-2$; hence conditional on the ideal
past the labels $B_{a-1},\ldots,B_R$ are still independent uniform. Include the independent random seed
in the past. Given the labels, fresh outcomes within a batch have product laws. The variation distance
between the real and ideal transition kernels on an ideal past, averaged over labels, is at most
$C/\sqrt L$ times the number of sites used in that batch by the product variation inequality and
\eqref{eq:hide}. This holds even for multiple sites carrying the same two labels: we sum the conditional
variation distances before averaging over labels. Inductively the variation between the joint laws of
labels and transcript is at most $Ct/\sqrt L$: applying the real kernel contracts the previous distance,
and changing kernels on the ideal law costs the stated increment, with total batch size at most $t$.

In the ideal experiment $B_R$ is independent of the transcript, so every guessing rule succeeds with
probability $1/L$. Applying the optimal real rule under both laws gives
\[
 \E_T\max_b\Pr(B_R=b\mid T)\le 1/L+Ct/\sqrt L.
\]
By Markov's inequality, except on a vanishing fraction of real transcripts there is a first level
$j$ whose posterior maximum is below $0.9$. For $j=0$ measure two untouched copies in the basis and test
equality. The conditional joint probability is one, versus at most $0.9$ for independent marginals.

For $j\ge1$ let $a$ be a modal value of $B_{j-1}$, with posterior probability $u\ge0.9$. Measure both
copies with the decomposition $(P_{ab})_b$ and test equality. The conditional joint probability is at
least $u$. Put $q_b=\Pr(B_{j-1}=a,B_j=b\mid T)$. A single outcome has probability $p_b=q_b+e_b$ with
$0\le e_b\le0.01$ by \eqref{eq:cross}. On the product of marginals the equality probability satisfies
\[
 \sum_b p_b^2=\sum_b q_b^2+\sum_b e_b(p_b+q_b)\le0.9u+0.02,
\]
since $q_b\le\Pr(B_j=b\mid T)<0.9$. This gives a gap at least $0.07$.
Each cohort retains at least $L-t$ sites. Thus the uniformly sampled pair lies in the selected cohort
with probability at least $(L-t)(L-t-1)/(n(n-1))$, proving the claimed squared-norm lower bound.
\end{proof}

For fixed common measurements and uniform disjoint sampling, choosing the pair last gives exactly the
same law as drawing the ordered disjoint tuple in advance and not using the target indices to condition.
The theorem does not permit conditioning tailored to a preannounced pair. It makes no claim for joint
measurements or unrestricted sequential feedback: the labels can be read successively by starting at
level zero and using each answer to choose the next decomposition. The obstruction is to the conditional
product test, not to separable approximation.

\end{document}